\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,needspace}
\usepackage{tabularx,tikz}
\usetikzlibrary{arrows.meta,calc}
\colorlet{ink}{black}
\colorlet{muted}{black!75}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.2in,textheight=9in,centering]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Arithmetic and Local Reconstruction of WZW Tensor Categories},
  pdfauthor={Ce Shen},
  pdfkeywords={WZW category, quantum group, Hopf link, arithmetic reconstruction,
    affine wall crossing, modular tensor category},
  pdfsubject={Reconstruction of tensor categories at roots of unity}}
\usepackage{bookmark}

\renewcommand{\arraystretch}{1.15}
\newtheorem{major}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\running}[1]{\Needspace{4\baselineskip}%
  \subsection*{\texorpdfstring{$E_{8,2}$}{E8 at level two}. #1}}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\one}{\mathbf 1}
\newcommand{\id}{\mathrm{id}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\I}{I_k}
\newcommand{\ac}{\overline I_k}
\newcommand{\wall}{\mathcal W_k}
\newcommand{\gen}{\mathcal G_k}
\newcommand{\Cat}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\K}{\kappa}
\newcommand{\la}{\lambda}

\newcommand{\lev}{\operatorname{lev}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\hs}[1]{\mathsf h(#1)}
\newcommand{\e}{\mathrm e}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\DOI}[2]{\href{https://doi.org/#1}{\emph{#2}}}

\makeatletter
\renewcommand{\@setauthors}{%
  \begin{center}
    {\small\scshape\authors\par}
    \vspace{4pt}
    \footnotesize
    \def\address##1##2{##2\par}
    \def\email##1##2{\href{mailto:##2}{\texttt{##2}}\par}
    \addresses
  \end{center}
  \global\let\addresses\@empty
}
\makeatother

\title[Arithmetic and Local Reconstruction of WZW Categories]%
  {Arithmetic and Local Reconstruction\\ of WZW Tensor Categories}
\author{Ce Shen}
\address{Beijing Institute of Mathematical Sciences and Applications (BIMSA)\\
  Huairou District, Beijing 101408, China}
\email{shence@bimsa.cn}
\date{December 17, 2026}

\begin{document}

\begin{abstract}
We give a uniform construction of the quantum-group Wess--Zumino--Witten
categories from local tensor products and ribbon observables.
An arithmetic reconstruction principle over number fields recovers a
family of moments from one exact scalar. It allows one coefficient of
arbitrary size and requires a bound on the conjugates of the remaining
coefficients. A sign condition on the discrepancies or a rank condition
on their support then gives uniqueness.

For every irreducible root system, one Hopf-link colour works at all
levels. The required characters of cyclic highest-weight modules have
level at most twice the largest comark. At the first affine crossing in
types $D$ and $E$, the scalar tests determine only the combined
contribution of two labels. Bounds on a single Hom space recover the
negligible indecomposable summand, its Loewy layers and the quiver algebra
of the two-simple Serre subcategory. We obtain tensor closure and the WZW
modular data without tensor product filtrations or a classification of
tilting modules.

Under a local ribbon deformation the radical part of an open Hopf-link
operator is given by a normal derivative of its character. The open loop
of the same colour generates the endomorphism algebra of the
indecomposable.
\end{abstract}

\maketitle

\part{Arithmetic reconstruction and the closed alcove}\label{part:arithmetic}

\section{Introduction}\label{sec:intro}
\begingroup
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt plus 2pt minus 1pt}
\setlength{\belowdisplayshortskip}{6pt plus 2pt minus 1pt}

One construction of the Wess--Zumino--Witten (WZW) categories uses
the fusion quotient of tilting modules at a root of unity
\cite{AP,Sawin}. Another uses small tensor generators and projections
onto summands \cite{Wenzl}. As the level increases, the alcove of
dominant weights grows. How much categorical information can be
reconstructed from bounded ribbon observables?

Consider the adjoint module $L_\theta$ of $E_8$ at level two. Its
multiplicity in its own fusion square is zero \cite[(17)]{UW}.
Before passage to the quotient, however, the tensor square has a
nonzero summand with the central character of $L_\theta$. Every simple
composition factor of this summand has nonzero quantum dimension.
What forces the entire summand to disappear, and which observables
detect the extension that is lost?

Colour one component of a Hopf link by $U$. The other strand gives a
natural endomorphism $Z_U$ when open and a scalar when closed.
Arithmetic bounds on conjugates let us extract several moments from
one closed link. When central characters coincide, these moments
determine a weighted sum. Translation to a neighbouring wall and back
gives two bounds on the dimension of a Hom space. The weighted sum
forces equality in both. Finally, a deformation of the coincident
eigenvalues determines the nilpotent part of the open loop.

\subsection{An arithmetic principle}
For a finite set $J$, weights $c=(c_x)_{x\in J}$ and a function $p$ on $J$, write
\[
                       M_c(p)=\sum_{x\in J}c_xp(x).
\]
Can one value $M_c(p)$ replace a list of moments? Fix a number field $K\subset\C$
with ring of integers $\mathcal O_K$. The house $\hs
z=\max_{\sigma:K\hookrightarrow\C}|\sigma(z)|$ measures the size of $z\in K$
across all embeddings.

\begin{major}[Arithmetic reconstruction principle]\label{thm:arithmetic}
Fix $a\in J$ and let $w=c-c'$ for $c,c'\in K^J$. Suppose that for some $\delta\in
K^\times$ and $B\ge1$,
\[
       \delta w_x\in\mathcal O_K\quad(x\in J),\qquad
       \sum_{x\ne a}\hs{\delta w_x}\le B .
\]
There is no size bound on $\delta w_a$. Take $\ell\ge1$ features
$\varphi_j:J\to\mathcal O_K$ of house at most $D\ge1$. For any integer $R\ge1+3BD$
put
\begin{equation}\label{eq:packed}
                 P_R=R^\ell+\sum_{j=0}^{\ell-1} R^j\varphi_j .
\end{equation}
Then $M_c(P_R)=M_{c'}(P_R)$ if and only if $c,c'$ have the same moments against
$1,\varphi_0,\ldots,\varphi_{\ell-1}$. This one equality implies $c=c'$ in either
case below, with $\varphi=(\varphi_j)_j$.
\begin{enumerate}
\item \textup{Positivity.} For $x\ne a$ we have $w_x\ge0$, and there is a real
linear functional $L$ on $\C^\ell$ such that $L(\varphi(x)-\varphi(a))>0$ for
every $x\ne a$.
\item \textup{Sparsity.} At most $\ell+1$ coefficients differ and the vectors
$(1,\varphi(x))$ at those labels are linearly independent over $K$.
\end{enumerate}
\end{major}

For distinct algebraic integer nodes $f_x$, the two features $f,|f|^2$ supply the
separating functional in \textup{(i)}. The powers $f,\ldots,f^\ell$ give the rank
condition in \textup{(ii)}. The radix bound involves neither the degree of $K$ nor
a minimum distance between nodes. Section~\ref{sec:arithmetic} proves the
principle and gives an explicit recovery procedure when the support is unknown.

\subsection{The WZW construction}
Let $\Phi$ be a finite, reduced, irreducible crystallographic root system. Write
$L_x$ for the simple module of highest weight $x$. At level $k$ the alcove labels
are the dominant weights of level at most $k$. We call the decomposition of
$L_c\otimes V$ for a specified small factor $V$ a \emph{row}. \emph{Calibration
through $h$} supplies the ordinary characters of cyclic highest-weight modules of
level at most $h$. Put $m=\max_i a_i^\vee$, the largest comark.

\begin{major}[Uniform local construction of WZW categories]\label{thm:main}
For each $\Phi$ there is a fixed colour prescription $C_\Phi$ independent of $k$.
In the ribbon setting of Section~\ref{sec:input}, at every integral level $k\ge0$,
the construction can be carried out with
\[
 \boxed{\ \text{calibration height}\ \le 2m,\qquad
         \text{number of probe colours}\ =1.\ }
\]
With the morphism estimates of Sections~\ref{sec:induction}
and~\ref{sec:neighbour}, these tests recover the quantum dimensions and surviving
generator multiplicities. In the quotient by negligible morphisms the full
additive subcategory on the alcove simples is tensor closed and modular, with the
WZW Hopf matrix, twists and fusion rules.
\end{major}

We use two kinds of rows. For each nonzero dominant $a$ of level at most
$k+1$, choose a fundamental weight $\omega_i$ with $a-\omega_i$ dominant
and use $L_{a-\omega_i}\otimes L_{\omega_i}$. For each alcove label
$\lambda$, use $L_\lambda\otimes L_g$ with $g$ in the generating set of
Section~\ref{sec:generators}. After transfer, $C_\Phi$ gives one exact
equation per row. The colour may be a large direct sum, and the number
of rows grows with $k$.

To apply Theorem~\ref{thm:arithmetic} we need a uniform bound on conjugates.
Although a reference dimension $Q_x$ can grow with $k$, its product
with the Weyl denominator $\delta$ is an alternating sum of $|W|$ roots
of unity, where $W$ is the Weyl group. Weight multiplicities of the small factor
bound the integer
coefficients of these sums. The one uncontrolled discrepancy occurs at
the top of a row in the induction and on a whole orbit at a crossing.

For $SU(2)_k$, the fundamental loop has eigenvalues $2\cos((j+1)\pi/(k+2))$. The
minimum gap tends to zero with increasing $k$, yet the same integral colour works
throughout. Section~\ref{sec:su2} computes a row at level six.

\subsection{The first affine crossing and the open loop}
Write $\theta$ for the highest root, $\la_i=\langle\la,\alpha_i^\vee\rangle$ and
$M_{[\la]}$ for the primary summand of $M$ at the central character of $L_\la$. At
the first crossing two labels give the same features in
Theorem~\ref{thm:arithmetic}. The following result resolves the obstruction to
Theorem~\ref{thm:main}.

\begin{major}[Categorical reconstruction at the first affine wall]\label{thm:wall}
In types $D_n$ $(n\ge4)$ and $E_6,E_7,E_8$, let $\la$ be dominant of level
$k\ge2$, put $\nu=\la+\theta$ and set $r=\#\{i:\la_i>0\}$. Before the trace
quotient,
\[
       (L_\la\otimes L_\theta)_{[\la]}
          \simeq L_\la^{\oplus(r-1)}\oplus T_\la .
\]
The negligible indecomposable $T_\la$ has Loewy layers $L_\la,L_\nu,L_\la$ from
head to socle and $\End(T_\la)\simeq\C[\varepsilon]/(\varepsilon^2)$. It is the
projective cover and injective hull of $L_\la$ in the Serre subcategory on these
two simples. This subcategory is equivalent to the finite-dimensional
representations of the quiver with relation
\[
       0\ \rightleftarrows\ 1,\qquad (1\longrightarrow 0\longrightarrow 1)=0 ,
\]
where $0,1$ label $L_\la,L_\nu$ respectively. Its basic algebra has dimension five.
\end{major}

In the opening example $r=1$, so the entire primary summand disappears. To detect
it we keep the strand open. Let $t_\la$ denote the shifted torus point of $\la$
and $\partial_\theta$ differentiation normal to the affine wall.

\begin{major}[Infinitesimal reconstruction of ribbon operators]\label{thm:derivative}
In the setting of Theorem~\ref{thm:wall} assume in addition the local ribbon
deformation of Section~\ref{sec:deriv}. Let $\vartheta_\la$ be the scalar twist on
$L_\la$ and put $\mathcal N=\vartheta_\la^{-1}\vartheta_{T_\la}-\id$. Then
$\mathcal N\ne0$, $\mathcal N^2=0$ and $\operatorname{im}\mathcal N\simeq L_\la$.
For each probe $U$ admitting the specified lift, with character $p_U$,
\begin{equation}\label{eq:derivative}
 \boxed{\displaystyle
 Z_U|_{T_\la}=p_U(t_\la)\id-(\partial_\theta p_U)(t_\la)\mathcal N .}
\end{equation}
For the fixed colour $C_\Phi$ of Section~\ref{sec:packing}, the derivative is
nonzero. In particular $Z_{C_\Phi}|_{T_\la}$ generates $\End(T_\la)$.
\end{major}

\subsection{Relation to earlier work}
Encoding coefficients by evaluation at a large integer is familiar from Kronecker
substitution \cite[Section~3.1]{Harvey}. Huang and Gao \cite[Theorem~2.1]{HG}
recover a polynomial from one evaluation for coefficients in a finite set, using
the size and spacing of that set. In Theorem~\ref{thm:arithmetic} a single
unbounded coefficient can affect every moment. We use the constant moment to
control its contribution and integrality across all embeddings to obtain a radix
valid over varying number fields.

The existence of the WZW category and its numerical fusion rules are classical.
Our question concerns the inputs needed to establish them, and the information one
can still recover before quotienting.

Wenzl's construction \cite{Wenzl} already uses small generators and projections.
For the products outside type $E_8$ see \cite[Theorem~4.4 and Remark~4.6]{CP}. The
discussion after Proposition~31.13 and the proof of Lemma~32.18 in \cite{CGP}
treat the joint $E_8$ summand, its one-dimensional highest line and a choice of
complement. Here restriction to that line bounds a Hom space. The proof uses no
orthogonal projection.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.18\linewidth}>{\raggedright\arraybackslash}p{.35\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Problem & Earlier results & Reconstruction step\\
\midrule
Tensor closure & Fusion quotients of tilting modules \cite{AP},
\cite[Thms.~5--6]{Sawin} & Prove stability under a set of small generators, then
pass to retracts.\\[3pt]
Fusion rules & The adjoint diagonal is known \cite[(17)]{UW}. & Derive the
surviving copies from a trace equation and two Hom bounds.\\[3pt]
Characters & Specialization of intertwiners between alcove Weyl modules
\cite[Lemma~3.7]{Kirillov} & Supply characters on a bounded list. Recover the
remaining interior characters after modularity.\\[3pt]
Separation & Affine central characters \cite[Thm.~1]{Sawin} and fusion generators
\cite{GW} & Choose one integral colour for all levels before proving
closure.\\[3pt]
Translation & Neighbouring summands and translation rules \cite{Sawin,Ko} &
Determine the translated multiplicities and the two-simple category
locally.\\[3pt]
Radical action & Ribbon Jordan forms and logarithmic derivatives in rank one
\cite{FGST,Murakami} & Compute the open loop on first-crossing summands in types
$D$ and $E$.\\
\bottomrule
\end{tabularx}
\end{center}

The neighbouring summand has a direct antecedent in \cite[Lemma~11]{Sawin}.
Compare also the vanishing of a translated simple and the multiplicity two on
translation back in \cite[Proposition~2.2(3)--(4)]{Ko}, under its linkage
hypotheses. We deduce both facts from equality in the rank estimates. In their
preprint Gannon and Walton \cite[pp.~4--5]{GW} distinguish generators drawn from
the simple basis from a linear combination with simple spectrum. Our integral
colour is allowed to be reducible and serves as a probe. The objects that generate
the tensor category are specified separately.

The reconstruction concerns the full additive subcategory supported on the alcove
images. In the crossing cases this is a proper subcategory of the ambient trace
quotient (Corollary~\ref{cor:proper}). We make no assertion of an equivalence with
a vertex operator algebra category.

\subsection*{Organization}
Part~\ref{part:arithmetic} develops the arithmetic argument.
Section~\ref{sec:arithmetic} proves Theorem~\ref{thm:arithmetic} and gives a
decoding procedure for sparse data. Section~\ref{sec:input} constructs the
colour and derives the transfer identity. Section~\ref{sec:induction}
recovers quantum dimensions through the first wall and the surviving
multiplicities in the closed alcove.

Part~\ref{part:crossing} treats the remaining generator products.
Section~\ref{sec:neighbour} proves Theorem~\ref{thm:wall} using the
combined coefficient obtained from Theorem~\ref{thm:arithmetic}.
Section~\ref{sec:modular} completes the proof of Theorem~\ref{thm:main}
and gives an alternative using a maximum principle.
Section~\ref{sec:deriv} adds the deformation needed for
Theorem~\ref{thm:derivative}. Section~\ref{sec:examples} discusses
quantitative bounds and further questions. Appendix~\ref{app:technical}
contains auxiliary proofs and describes the supplementary checks.
\endgroup

\Needspace{10\baselineskip}
\section{Arithmetic reconstruction}\label{sec:arithmetic}
The difficulty in \eqref{eq:packed} is that one coefficient can be arbitrarily
large. Its contribution occurs in every moment, so there is no a priori bound on
any of the digits. We put the constant moment in the highest position. If it is
nonzero it controls all the others. If it vanishes, the same calculation bounds
the remaining digits absolutely.

\subsection{Extracting the moments}
\begin{proof}[Proof of Theorem~\ref{thm:arithmetic}]
Assume the two observations agree. Put $z_x=\delta w_x$, $Z=\sum_xz_x$ and
$u_j=\sum_x z_x\varphi_j(x)$. These are algebraic integers and
\begin{equation}\label{eq:momentzero}
                 R^\ell Z+\sum_{j<\ell}R^j u_j=0 .
\end{equation}
The house is subadditive and submultiplicative. Substituting $z_a=Z-\sum_{x\ne a}z_x$ gives
\[
       \sum_x\hs{z_x}\le\hs Z+2B,\qquad
       \hs{u_j}\le D(\hs Z+2B).
\]
If $Z\ne0$, then $\hs Z\ge1$ by the norm formula. Thus $\hs{u_j}\le (R-1)\hs Z$.
Taking houses in \eqref{eq:momentzero} would give
\[
 R^\ell\hs Z\le\sum_{j<\ell}R^j(R-1)\hs Z=(R^\ell-1)\hs Z,
\]
a contradiction. Hence $Z=0$ and $\hs{u_j}\le 2BD<R$. Now $u_0/R$ is an algebraic
integer of house less than one, so $u_0=0$. Divide by $R$ and repeat. Dividing the
resulting identities by $\delta$ proves equality of the moments. The converse is
linearity.

In case \textup{(i)}, subtracting $\varphi(a)$ times the constant moment yields
\[
              \sum_{x\ne a} w_x\big(\varphi(x)-\varphi(a)\big)=0 .
\]
Apply $L$. Each term with $w_x\ne0$ would be strictly positive. The constant
moment then gives $w_a=0$. Positivity is used in the chosen embedding after
cancelling $\delta$, which can be nonreal. In case \textup{(ii)}, the moment
identities give a linear dependence with coefficients $w_x$ on the support of $w$,
which must therefore be empty.
\end{proof}

\subsection*{Two choices of features}
Let $f$ have distinct algebraic integer values of house at most $H\ge1$, adjoining
their complex conjugates to $K$ if necessary. For $\varphi=(f,|f|^2)$ take
$D=H^2$. The functional $L(u,v)=\operatorname{Re}(v-2\overline{f_a}u)$ gives
\[
              L(\varphi(x)-\varphi(a))=|f_x-f_a|^2 .
\]
For $\varphi=(f,\ldots,f^\ell)$ take $D=H^\ell$. Any $\ell+1$ or fewer augmented
vectors are independent by the Vandermonde determinant.

The sign condition in \textup{(i)} compares a candidate with a reference. Two
nonnegative candidates need not be distinguishable. At the nodes $0,1,2,3$, the
vectors $(1,0,3,0)$ and $(0,3,0,1)$ both have moments $(4,6,12)$ against
$1,f,|f|^2$. Their exact encoded observations agree for every $R$.

\subsection{Recovery with unknown support}
A bound on each candidate gives twice that bound on their difference. This yields
recovery from a single value without a reference vector.

\begin{cor}[One scalar on a sparse class]\label{cor:sparse}
Fix $J,a,K,\delta$ and $f$ as above. Let $b\ge1$ and $s\ge1$ be given, with $s$
integral. Suppose $\delta c_x\in\mathcal O_K$ for every $x$ and
\[
       \sum_{x\ne a}\hs{\delta c_x}\le b,\qquad
       \#\{x\ne a:c_x\ne0\}\le s .
\]
For $\ell=2s$, $\varphi=(f,\ldots,f^\ell)$ and $R\ge1+6bH^\ell$ integral,
$M_c(P_R)$ determines all entries of $c$, including the unrestricted entry at $a$.
\end{cor}
\begin{proof}
The union of the two supports together with $a$ has size at most $2s+1$. Apply
Theorem~\ref{thm:arithmetic}\textup{(ii)} with $B=2b$ and $D=H^\ell$.
\end{proof}

\subsection*{Decoding a nonzero observation}
In fact one can recover the moments first, for any features bounded by $D$ and
$R\ge1+6bD$. Put $z_x=\delta c_x$, $S=\delta M_c(P_R)$, $Z=\sum_xz_x$ and
\[
 E_j=\sum_{x\ne a}z_x\big(\varphi_j(x)-\varphi_j(a)\big).
\]
Then $S=P_R(a)Z+\sum_{j<\ell} R^j E_j$ and $\hs{E_j}\le2bD$. For each embedding
$\sigma$ we have $|\sigma(P_R(a))|\ge R^\ell-D\sum_{j<\ell}R^j$. Consequently
\[
              \hs{S/P_R(a)-Z}\le\frac{2bD}{R-1-D}\le\frac25 .
\]
There is a unique algebraic integer within house $2/5$ of $S/P_R(a)$, since two
such integers would differ by an algebraic integer of house less than one.
Subtract $P_R(a)Z$ from $S$. Reduction modulo $R\mathcal O_K$ determines $E_0$
uniquely within house $2bD<R/2$. Subtract $E_0$, divide by $R$ and repeat. These
searches are finite since the simultaneous embeddings of $\mathcal O_K$ form a
lattice in the Minkowski space. The feature moments are
$(E_j+Z\varphi_j(a))/\delta$. In Corollary~\ref{cor:sparse} one can now solve the
Vandermonde systems on the possible supports and retain the unique admissible
vector.

\begin{example}[A Gaussian integer of arbitrary size]\label{ex:gaussian}
Take the nodes $\mathrm i,1,-1,-\mathrm i$, with $f_a=\mathrm i$,
$\delta=b=s=H=1$. Then $R=7$ and $P_R=49+f+7f^2$. Suppose the observed value is
$(42+\mathrm i)M+55$ for some $M\in\Z[\mathrm i]$. Dividing by $P_R(a)=42+\mathrm
i$ and taking the nearest Gaussian integer gives $Z=M+1$. The remainder
$13-\mathrm i=(-1-\mathrm i)+7\cdot 2$ gives $E_0=-1-\mathrm i$ and $E_1=2$. There
is one occupied node $x$ away from $a$. Since $E_1/E_0=f_x+\mathrm i$, its value
is $f_x=-1$. Thus $c_x=1$ and $c_a=M$.
\end{example}
The procedure uses exact arithmetic. We make no claim about stability under
rounding or the cost of the searches.

\Needspace{9\baselineskip}
\section{Ribbon observables at roots of unity}\label{sec:input}
\subsection{Classical reference data}
Let $\Phi$ be reduced, irreducible and crystallographic with weight lattice $P$,
highest root $\theta$ and fundamental weights $\omega_i$. Normalize long roots to
have squared length two. Write
\[
 \lev(x)=(x,\theta),\qquad a_i^\vee=\lev(\omega_i),\qquad
 m=\max_i a_i^\vee,\qquad I_k=\{x\in P_+:\lev(x)\le k\}.
\]
We call $\I$ the interior, $\wall=I_{k+1}\setminus I_k$ the first wall, and
$\ac=I_{k+1}$ the closed region. The shift by $\rho$ explains this terminology.

Let $W$ be the finite Weyl group, $Q^\vee$ the coroot lattice, $\rho$ the half sum
of the positive roots and $\eta$ the highest short root. Put $\eta=\theta$ in
simply laced type. We identify the real Cartan space with its dual by the
invariant inner product. Set
\[
 \K=k+h^\vee,\qquad h^\vee=1+(\rho,\theta),\qquad
 t_x(\mu)=\exp\big(2\pi\mathrm i(\mu,x+\rho)/\K\big)\quad(\mu\in P).
\]
These points belong to the torus $\operatorname{Hom}(P,S^1)$. The shifted affine
action on $x$ is the ordinary action of $W\ltimes\K Q^\vee$ on $x+\rho$. The
shifted points for $\ac$ lie in the closed fundamental alcove and avoid the finite
simple walls.

Write $V_x^{\cl}$ for the irreducible classical module, $\chi_x$ for its Weyl
character and $N_{cg}^x$ for the multiplicity in $\chi_c\chi_g$. Define the
alternant $A_\mu(t)=\sum_{w\in W}\det(w)t(w\mu)$ and put
\[
 \delta=A_\rho(t_0),\qquad Q_x=\chi_x(t_0),\qquad
 S_{xy}=Q_x\chi_y(t_x).
\]
The symbols $Q_x$ and $S_{xy}$ refer to ordinary characters evaluated at torsion
points. We have not identified them with categorical dimensions or traces.

\begin{lemma}\label{lem:alternant}
For all dominant $x,y$,
\begin{equation}\label{eq:reciprocity}
 \delta Q_x=A_\rho(t_x),\qquad
 \delta S_{xy}=A_{y+\rho}(t_x)=A_{x+\rho}(t_y).
\end{equation}
In particular $\delta\ne0$, $Q_x>0$ for $x\in\I$ and $Q_x=0$ on $\wall$. The
matrix $S$ on $\I$ satisfies $S^*S=(\sum_{x\in\I}Q_x^2)\id$.
\end{lemma}
\begin{proof}
Exchange $w$ and $w^{-1}$ in the alternant. Multiplying the Weyl character
identity by its denominator before evaluation proves the formulas even at a
singular point. The sine product is
\[
 Q_x=\prod_{\alpha>0}
     \frac{\sin(\pi(x+\rho,\alpha)/\K)}
          {\sin(\pi(\rho,\alpha)/\K)} .
\]
All arguments in the numerator are in $(0,\pi)$ in the interior. The highest-root
factor vanishes on the first wall.

For the matrix assertion, the pairing $\exp(2\pi\mathrm i(u,v)/\K)$ on $P/\K
Q^\vee$ is perfect because the lattice dual to $P$ is $Q^\vee$. The unitary
Fourier transform preserves the alternating subspace for $W$. On a singular orbit
a stabilizing reflection forces every alternating function to vanish. The regular
orbits are free and have representatives $x+\rho$ for $x\in\I$, by the affine
alcove description. In the orthonormal basis of alternating orbit sums the
transform has entries $|P/\K Q^\vee|^{-1/2}A_{y+\rho}(t_x)$. Hence $S$ is unitary
up to a scalar, whose modulus is determined by its vacuum column.
\end{proof}

\subsection{The representation-theoretic inputs}\label{sec:inputs}
Work over $\C$ in the category $\Cat$ of finite-dimensional integrable type-one
modules for Lusztig's divided-power quantum group with its full $P$-grading and
the weight form of the ribbon structure. If $d$ is the ratio of squared long and
short root lengths, use parameter $v=\exp(\pi\mathrm i/(d\K))$ and
$q_i=v^{d(\alpha_i,\alpha_i)/2}$. We take the Cartan phases on $P$ determined by
$\exp(\pi\mathrm i(\mu,\gamma)/\K)$. The opposite braiding convention conjugates
the displayed link and twist values. For the integral form and the weight
extension see \cite[Sections~1--2 and Theorem~4]{Sawin} and \cite{LusztigBook}. We
record the inputs to specify exactly how much representation theory is used.

\begin{enumerate}
\item Tensor products are exact, duality is rigid, and finite-length objects have
weight-preserving morphisms. A simple $L_x$ is determined by its dominant highest
weight, has top line $\C v_x$, and all its weights are $\le x$ in the root order.
Characters are $W$-invariant. We use divided-power triangular decomposition and
the simple-root string relations. In particular $F_jv_x=0$ if $x_j=0$, and on the
lowest covector of $L_x^\vee$ the operators $E_j^{(n)}$ vanish for $n>x_j$. We
take $\Delta E_i=E_i\otimes K_i+1\otimes E_i$.
\item Write $Z_U$ for the partial pivotal trace of the double braiding with $U$
and $H(M,U)=\tr_q(Z_U|_M)$. Let $p_M=\ch M$ and $d_M=\dim_q M$, with
$d_x=d_{L_x}$. For a cyclic highest-weight module $M$ of highest weight $x$ with
top line, the loop and the twist are
\begin{equation}\label{eq:input}
 Z_U|_M=p_U(t_x)\id_M,\qquad
 \vartheta_M=\exp\big(\pi\mathrm i(x,x+2\rho)/\K\big)\id_M .
\end{equation}
Indeed in the triangular formula for the double braiding the raising part kills
the highest vector and nonzero weight shifts on the traced strand have zero trace.
The Cartan factor and the pivot give the indicated evaluation. Naturality and
cyclicity extend the action on that vector to $M$. Symmetry of the closed link
gives $d_M=H(\one,M)=p_M(t_0)$ for every $M$. The pivotal trace is ordinary trace
with the action of the pivot inserted, so $H$ is additive on short exact sequences
in either variable. This use of additivity takes place before passing to the
quotient.
\item For $\lev(b)\le h$ use cyclic highest-weight modules $\Delta_b$ with
$p_{\Delta_b}=\chi_b$. In the usual model, localize the generic parameter ring at
the specified parameter and span by negative divided-power words on a generic
highest vector. Straightening gives stability. The weight spaces are finite
torsion-free modules over a discrete valuation ring and have their generic ranks.
The top line and the spanning property survive specialization. This construction
only uses the ordinary generic character formula for the listed labels. Our main
construction takes $h=2m$. Ordinary classical characters $\chi_x$ at arbitrary
weights remain available as reference functions.
\end{enumerate}

For the positivity argument we use the integral string property \eqref{eq:strings}
only on fundamental representations. Section~\ref{sec:packing} gives an
alternative with larger calibration height that avoids this property.
Section~\ref{sec:neighbour} verifies the required simple-root actions on the
adjoint representation. We never assume a linkage classification for extensions.

A morphism $u:M\to N$ is negligible if $\tr_q(wu)=0$ for every $w:N\to M$. These
morphisms form a tensor ideal by cyclicity and partial trace. An object is
negligible when its identity is. A simple is negligible precisely when its
dimension is zero. Tensoring a negligible object with any object, and taking a
retract of a negligible object, preserve negligibility. Compare
\cite[Section~2]{EO}.

\subsection{Transfer from a cyclic module}
Consider a row $X=L_c\otimes V$ in which only the small factor $V$ has known
formal character. If one closes the probe strand first, the result involves
unknown composition factors of $X$. Closing the other strand first leads instead
to a formula in which the only unknown from $L_c$ is its dimension.
\begin{prop}[Transfer]\label{prop:transfer}
Suppose $c\in I_k$, $p_V=\chi_g$ and $X=L_c\otimes V$. For every calibrated $b$,
\begin{equation}\label{eq:transfer}
 H(X,\Delta_b)=d_c\chi_b(t_c)\chi_g(t_b)
       =\frac{d_c}{Q_c}\sum_y N_{cg}^y Q_y\chi_b(t_y).
\end{equation}
The last equality between the trace and the weighted sum extends to a colour $U$
whose character is in the linear span of the calibrated characters, replacing
$\chi_b(t_y)$ by $p_U(t_y)$.
\end{prop}
\begin{proof}
Taking the partial trace over $X$ leaves $Z_X$ acting on $\Delta_b$. By \eqref{eq:input},
\[
 H(X,\Delta_b)=Q_b p_{L_c}(t_b)\chi_g(t_b)
             =H(L_c,\Delta_b)\chi_g(t_b).
\]
Taking the partial trace over $\Delta_b$ in the last link gives
$H(L_c,\Delta_b)=d_c\chi_b(t_c)$. On the classical side apply
\eqref{eq:reciprocity} to write the sum as $Q_b\chi_c(t_b)\chi_g(t_b)$, then apply
it again at $c$. The only division is by $Q_c>0$. Finally formal character is
injective on the complexified Grothendieck group, by triangularity of simple
characters with leading term one. Additivity of $H$ proves the extension.
\end{proof}

The calculation uses no formula for $p_{L_c}$. In particular it works when
$Q_b=0$. For a composite colour the proof uses its class in the Grothendieck
group. An open loop on an arbitrary tensor product need not be scalar.

\subsection{A colour independent of the level}\label{sec:packing}
We now realize the features of Theorem~\ref{thm:arithmetic} by characters. At a
torsion point a character of dimension $d$ is a sum of $d$ roots of unity, hence
an algebraic integer of house at most $d$ regardless of the torsion order.

Number the simple roots. Write $D_i=\dim V^{\cl}_{\omega_i}$ and put
\begin{equation}\label{eq:colour}
 b_i=\prod_{j<i}(2a_j^\vee D_j+1),\qquad
 Y=\bigoplus_i\Delta_{\omega_i}^{\oplus b_i},\qquad
 f=p_Y,\qquad D_Y=\dim Y .
\end{equation}
At torsion points $t,t'$ equality $f(t)=f(t')$ implies equality of the first
fundamental character values. Indeed their difference is divisible by
$2\lev(\omega_1)D_1+1$ in the ring of integers of a common cyclotomic field and
has house at most $2D_1$. Cancel and repeat for the other nodes. The extra factors
$\lev(\omega_i)$ in \eqref{eq:colour} are useful for the derivative in
Section~\ref{sec:deriv}. The fundamental characters generate $\Z[P]^W$ by
subtraction of highest terms. Invariants distinguish finite Weyl orbits on the
torus by Laurent interpolation followed by averaging. Thus equality of $f(t_x)$
and $f(t_y)$ is equivalent to shifted affine conjugacy.

Take as small factors the fundamental modules and, outside type $A$, the
highest-short-root module. Let $D_*$ be their largest classical dimension. Set
\begin{equation}\label{eq:radix}
 B=|W|D_*,\qquad D=D_Y^2,\qquad R=1+3BD .
\end{equation}
Our probe and its character on the compact torus are
\begin{equation}\label{eq:actualcolour}
 C_\Phi=\one^{\oplus R^2}\oplus Y\oplus(Y\otimes Y^\vee)^{\oplus R},
 \qquad p_{C_\Phi}=R^2+f+R f\bar f .
\end{equation}
The bar indicates restriction of the dual character to the compact torus. The
character $p_{C_\Phi}$ separates the same orbits as $f$, since $2D_Y<R$ and one
can reduce a difference modulo $R$ as above. Every term in the classical expansion
of $f\bar f$ has level at most $2m$, by dominance of $\theta$. Thus
Proposition~\ref{prop:transfer} applies to $C_\Phi$. In particular we need no
filtration of $Y\otimes Y^\vee$ by the calibrated modules.

\begin{remark}[An alternative using more cyclic characters]\label{rem:alt}
If the signs of the discrepancies are unknown, we can interpolate on a bounded set
of candidate labels. Let $s=\max_i|\wt V^{\cl}_{\omega_i}|$ count distinct
weights. Set $l=s-1$, $D=D_Y^l$ and $R=1+3BD$ with $B$ as in \eqref{eq:radix}.
Take
\begin{equation}\label{eq:signed}
 C'_\Phi=\one^{\oplus R^l}\oplus
       \bigoplus_{j=1}^{l}(Y^{\otimes j})^{\oplus R^{j-1}} .
\end{equation}
Since $s\ge2$, reduction modulo $R$ again gives separation. Each power $f^j$ has a
classical expansion through level $jm$, so calibration through $m(s-1)$ suffices.
This choice replaces the integral string argument by a Vandermonde calculation.
\end{remark}

\subsection{What the trace determines}
Compare two evaluations of a local row. Let $w_x$ be the difference of their
coefficients at label $x$, including quantum dimension. Write $C$ for either
colour with the corresponding calibration.
\begin{prop}\label{prop:row}
Let $J\subseteq\ac$ contain $a$, and suppose the discrepancies $w_x$ satisfy
\begin{equation}\label{eq:discrepancy}
 \delta w_a\ \text{is an algebraic integer},\qquad
 w_x=e_x Q_x\ (x\ne a),\qquad
 e_x\in\Z,\quad \sum_{x\ne a}|e_x|\le D_* .
\end{equation}
Assume $\sum_{x\in J} w_x p_C(t_x)=0$. Then all $w_x$ vanish in either of the
following cases.
\begin{enumerate}
\item $C=C_\Phi$ and $w_x\ge0$ off $a$.
\item $C=C'_\Phi$ and $|J|\le s$.
\end{enumerate}
\end{prop}
\begin{proof}
For $x\ne a$, the alternant identity \eqref{eq:reciprocity} gives
\[
                  \delta w_x=e_x A_\rho(t_x),\qquad
                  \sum_{x\ne a}\hs{\delta w_x}\le |W|D_* = B .
\]
Clearing the Weyl denominator removes the dependence on the level even when the
$Q_x$ grow. The nodes $f_x=f(t_x)$ are distinct since $\ac$ meets each shifted
orbit at most once. For $C_\Phi$, Theorem~\ref{thm:arithmetic} with features
$f,|f|^2$ recovers
\begin{equation}\label{eq:three}
 \sum_xw_x=0,\qquad \sum_xw_x f_x=0,\qquad
                  \sum_xw_x|f_x|^2=0.
\end{equation}
The positivity case applies by Section~\ref{sec:arithmetic}. For $C'_\Phi$ the
powers through $s-1$ give the sparsity case. Here the support of the difference is
already bounded by $|J|\le s$, so there is no doubling as in
Corollary~\ref{cor:sparse}.
\end{proof}

If the constant, linear and squared-modulus moments are kept separate, the
positivity proof works directly from \eqref{eq:three}, with no need for the large
multiplicities in \eqref{eq:actualcolour}. The single equation uses exact equality
in a number field.

There are two limits to the conclusion. A term of known zero dimension contributes
nothing to the trace. Moreover, whenever several labels lie in one affine orbit,
all probe characters take the same value on them. Even allowing every closed
Hopf-link test then gives only the sum of the dimension-weighted coefficients in
that orbit.

\Needspace{9\baselineskip}
\section{Reconstruction inside the closed alcove}\label{sec:induction}
We now pass from scalar equations to modules. Inside $\ac$ the common loop
separates all possible composition labels. The top weight of a predecessor row
supplies the one exceptional coefficient allowed in Proposition~\ref{prop:row}.

\subsection{Primary decomposition}
\begin{cor}[Semisimplicity through the first wall]\label{cor:closed}
Every object whose composition labels are in $\ac$ is semisimple. In particular,
$\Delta_b=L_b$ for every calibrated $b\in\ac$.
\end{cor}
\begin{proof}
Generalized eigenspaces of $Z_C$ give an exact primary decomposition. Two
different labels in $\ac$ have different eigenvalues since the shifted closed
fundamental alcove meets each orbit once. A self-extension of $L_x$ splits. A lift
of the top vector in weight $x$ is highest and generates a subobject with
one-dimensional top weight space by triangular decomposition. This subobject maps
onto the quotient and cannot contain the kernel copy. Induction on length proves
the first assertion. A cyclic highest-weight object with a single top line in this
semisimple region is simple.
\end{proof}
Also outside the closed region we denote by $M_{[x]}$ the generalized eigenspace
for the value at $x$. It contains precisely the composition factors in the
corresponding orbit, with their extensions.

If one specialized cyclic lattices for every label in $\ac$,
Corollary~\ref{cor:closed} would immediately give their simple characters. Our aim
is to keep that list bounded as $k$ grows. We will need the support and sign of a
discrepancy in a product with just one small factor.
\subsection{Restriction to the top line}
\begin{lemma}\label{lem:top}
Project a highest vector of weight $x$ in $L_c\otimes V$ onto $v_c\otimes V[x-c]$.
This projection is injective on the space of such vectors. In particular
\begin{equation}\label{eq:top}
 \Hom(L_x,L_c\otimes V)\lhook\joinrel\longrightarrow
 V[x-c]\cap\bigcap_j\bigcap_{n>c_j}\ker E_j^{(n)} .
\end{equation}
\end{lemma}
\begin{proof}
Choose a nonzero first-factor component of maximal height in a highest vector,
using the height $H(b)=\langle b,2\rho^\vee\rangle$. For $E_j^{(n)}$ project its
action to the first-factor weight obtained by adding $n\alpha_j$ to this
component. Every term acting in part on the second factor would have to start at a
strictly higher first-factor weight. Only the term $E_j^{(n)}$ on the first
factor, times an invertible Cartan factor on the second, remains. Thus the chosen
component is singular in the first factor. Simplicity places it on the top line.
This proves injectivity, also for differences of highest vectors.

Under rigidity the projection of an intertwiner is evaluation of $L_c^\vee\otimes
L_x\to V$ on the lowest covector paired with $v_c$ and the highest vector of
$L_x$. For $n>c_j$ the coproduct of $E_j^{(n)}$ kills this pair. This proves the
inclusion.
\end{proof}

\subsection{A bound from a single integral lattice}\label{sec:upper}
\begin{prop}\label{prop:hom}
For dominant $c,g,x$ one has
\begin{equation}\label{eq:hom}
 \dim\Hom(L_x,L_c\otimes L_g)\ \le\ N_{cg}^x.
\end{equation}
The proof uses an integral lattice only for $g$ and a nondegenerate contravariant
form on the simple $L_g$.
\end{prop}
The argument is given in Appendix~\ref{app:strings}. In brief, contravariant
duality converts the intersection of kernels in \eqref{eq:top} into a quotient by
images of lowering operators. A single integral basis adapted to all simple-root
strings computes the dimension of that quotient after specialization.

For comparison, the usual good-filtration theorem gives the inequality by
embedding both simples in costandard modules, filtering the product and using left
exactness of $\Hom(L_x,-)$ and the simple socles. See \cite[Section~3,
Corollaries~3--4 and Remark~2]{Sawin}. For three alcove Weyl modules Kirillov
gives an equality by specialization of intertwiners \cite[Lemma~3.7]{Kirillov}. In
the present proof only $g$ fundamental is used in Proposition~\ref{prop:hom}. The
other factors can have arbitrarily large highest weights.

\subsection{Induction through the wall}
\begin{theorem}\label{thm:induction}
For $a\in\ac$ one has $d_a=Q_a$. In each chosen predecessor row all interior
multiplicities agree with their classical values. In particular every first-wall
simple is negligible.
\end{theorem}
\begin{proof}
Induct on $H(a)=\langle a,2\rho^\vee\rangle$. This function is positive on each
fundamental weight and strictly increases under strict dominance. Start with
$d_0=1$. If $a\ne0$, choose $i$ with $a_i>0$ and set $g=\omega_i$, $c=a-g$. Then
$c\in\I$ and $H(c)<H(a)$, even when $c$ is in a different root-lattice coset. The
factor $L_g$ is calibrated and lies in $\ac$. Every composition label of
$X=L_c\otimes L_g$ is dominated by $a$, hence belongs to $\ac$.
Corollary~\ref{cor:closed} makes $X$ semisimple.

Write $m_x$ for the actual multiplicities and $N_x=N_{cg}^x$. The top $a$ occurs
once on both sides. The union $J$ of the supports is contained in $(c+\wt
V_g^{\cl})\cap P_+$ by Lemma~\ref{lem:top} and its classical analogue. More
precisely, both $m_x$ and $N_x$ are bounded by $\dim V_g^{\cl}[x-c]$, so
\begin{equation}\label{eq:l1}
       |J|\le s,\qquad \sum_{x\in J}|N_x-m_x|\le \dim V_g^{\cl}\le D_* .
\end{equation}
Since $d_c=Q_c$ by induction, Proposition~\ref{prop:transfer} gives $\sum_{x\in J}
w_x p_C(t_x)=0$ with
\begin{equation}\label{eq:deficits}
 w_a=Q_a-d_a,\qquad
 w_x=(N_x-m_x)Q_x\quad(x\ne a).
\end{equation}
The latter formula uses the induction hypothesis at every lower label, including
earlier walls. The number $\delta w_a$ is a cyclotomic integer because both
dimensions are character values on torsion points.

For $C_\Phi$, Proposition~\ref{prop:hom} gives $w_x\ge0$ away from $a$. For
$C'_\Phi$, \eqref{eq:l1} suffices. Proposition~\ref{prop:row} now gives $d_a=Q_a$
and equality of multiplicities wherever $Q_x>0$. The vanishing assertion follows
from Lemma~\ref{lem:alternant} and simplicity.
\end{proof}

Only equality of earlier dimensions was assumed in this induction. One could now
prove the ordinary character formula for the interior labels by a second induction
on the same rows. We postpone that formula until Section~\ref{sec:modular}, where
it will follow from modularity.

\subsection{A row of \texorpdfstring{$SU(2)_k$}{SU(2) at level k}}\label{sec:su2}
For type $A_1$ write $j$ for $j\omega_1$. The reference quantum dimension and the
eigenvalue of the fundamental loop are
\[
 Q_j=\frac{\sin((j+1)\pi/(k+2))}{\sin(\pi/(k+2))},\qquad
 f_j=2\cos\frac{(j+1)\pi}{k+2}.
\]
For $k\ge1$ and $1\le j\le k$ the candidates in $L_j\otimes L_1$ are $j-1$ and
$j+1$. Both reference multiplicities are one. Top projection bounds the lower
multiplicity by one. Here $s=2$, so \eqref{eq:signed} gives the same colour
$\one^{\oplus25}\oplus\Delta_1$ at every level. Indeed $B=4$, $D=2$ and $R=25$.
After clearing the Weyl denominator, Theorem~\ref{thm:arithmetic} recovers
\[
 w_{j-1}+w_{j+1}=0,\qquad f_{j-1}w_{j-1}+f_{j+1}w_{j+1}=0 .
\]
Since the cosine is strictly decreasing through the first wall, the two
coefficients vanish. In this two-point case no quadratic test is needed.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.08cm,y=1cm,ink,font=\small]
 \draw[muted!70] (-2.05,0)--(2.07,0);
 \foreach \v in {-2,-1,0,1,2}{
   \draw[muted!75] (\v,-.06)--(\v,.06);
   \node[below=4pt,text=muted] at (\v,0) {$\v$};}
 \foreach \j in {0,...,6}{
    \pgfmathsetmacro{\xx}{2*cos(180*(\j+1)/8)}
    \draw[ink!45] (\xx,.04)--(\xx,.32);
    \fill (\xx,0) circle[radius=2.4pt];
    \node[above] at (\xx,.30) {$\j$};}
 \draw[thick,fill=white] (-2,0) circle[radius=2.6pt];
 \draw[ink] (-2,.11)--(-2,.32);
 \node[above] at (-2,.30) {$7$};
 \node[right] at (2.05,.53) {$j$};
 \node[right] at (2.05,-.36) {$f_j$};
\end{tikzpicture}
\caption{The fundamental spectrum for $SU(2)_6$. Filled points are interior
labels. The open point is the first wall, $j=7$.}\label{fig:su2}
\end{figure}

\Needspace{5\baselineskip}
At $k=j=6$ the label $7$ lies on the wall (Figure~\ref{fig:su2}). With $m_5$
copies of $L_5$ the discrepancies are $w_5=(1-m_5)Q_5$ and $w_7=-d_7$. Since
$f_5-f_7=2-\sqrt2$, we obtain $m_5=1$ and $d_7=0$ without assuming a character
formula for $L_7$. Only $\overline L_5$ remains in the quotient.

\subsection{Generator rows within the closed region}\label{sec:generators}
Let $\gen$ consist of the nonzero minuscule weights in $\I$ and, outside type $A$,
the highest short root $\eta$ whenever $\eta\in\I$. This set is stable under
duality. A minuscule weight has level one. In unequal lengths $0<(\eta,\theta)<2$
by dominance and the strict length inequality, so $\eta$ has level one as well. In
simply laced types $D,E$, $\eta=\theta=\omega_p$ for one node $p$ and has level
two. All these small factors, when used, have their known characters by
calibration and Corollary~\ref{cor:closed}.
The following elementary calculation also supplies the Hom bounds needed in the
version without global bases.
\begin{lemma}\label{lem:rows}
Let $\lambda\in I_k$ and $g\in\gen$. The classical row for a minuscule $g$ has one
copy of every dominant $\lambda+\gamma$ with $\gamma\in Wg$. For $g=\eta$ the
nonzero shifts are the short roots, each with multiplicity one when the result is
dominant. The diagonal multiplicity is the number of short simple nodes $i$ with
$\lambda_i>0$. In the actual product each $\dim\Hom(L_x,L_\lambda\otimes L_g)$ is
at most this classical multiplicity.
\end{lemma}
\begin{proof}
Multiply $A_{\la+\rho}$ by the weight sum of the small representation. The
minuscule weights form one orbit. For $\eta$ every weight belongs to the root
lattice and its norm is at most that of $\eta$. In a shortest expression as a sum
of roots, distinct summands have nonnegative inner product, since two roots with
negative inner product either cancel or have a root as their sum. Thus a nonzero
weight is a single short root and has multiplicity one by Weyl symmetry. Leave the
zero multiplicity initially undetermined. In the alternating sum a shift onto a
finite wall contributes zero. A strictly negative shifted simple coordinate can
only arise from $-\alpha_i$ at an unoccupied short node. Reflection then subtracts
a single diagonal copy. Taking $\la=0$ first, the trivial representation has
multiplicity zero in $V_\eta^{\cl}$, so the zero weight has precisely one copy for
each short simple node. This proves the classical formulas.

For the Hom bound at a nonzero shift use Lemma~\ref{lem:top}. For the diagonal
project onto $v_\la\otimes z$ with $z\in L_\eta[0]$. At every unoccupied node $i$,
\eqref{eq:top} gives $E_i z=0$. The map $z\mapsto(E_i z)_i$ is injective on the
zero-weight space. Indeed the higher divided powers vanish there by the weight
list, so a vector in the kernel is singular. The only nonzero target lines are at
short simple nodes. Counting the remaining lines proves the assertion.
\end{proof}

When $\lev(\lambda)+\lev(g)\le k+1$, the product is semisimple. The dimension
equality of Theorem~\ref{thm:induction} and multiplicativity give
\[
             \sum_{x\in I_k}(N_{\lambda g}^x-m_x)Q_x=0 .
\]
Every summand is nonnegative. Thus the surviving generator row is precisely the
classical row restricted to the interior. Equivalently, in the first version the
same statement follows by expanding the one closed trace as in
Proposition~\ref{prop:row}. For either colour, the constant test alone also
follows from Theorem~\ref{thm:arithmetic} and the weight-space bound in
\eqref{eq:l1}, independently of the support size.

\clearpage
\part{Wall crossing, tensor closure and ribbon operators}\label{part:crossing}

\section{Reconstruction across the first affine wall}\label{sec:neighbour}
The remaining products have a level-two adjoint factor and a label of level $k$.
The top weight lies one step beyond the first wall. Two labels now lie in the same
shifted orbit, so the two-point system of Section~\ref{sec:su2} would have
determinant zero. We first recover their combined contribution. Translation to a
neighbouring wall and back then forces two bounds on a Hom dimension to agree,
determining the extension.

\subsection{The folded product}
It remains to treat exactly the rows
\[
  D_n,\ E_6,\ E_7,\ E_8,\qquad k\ge2,\quad\lev(\la)=k,\quad
  V=L_\theta,\quad X=L_\la\otimes V .
\]
Set $\nu=\la+\theta$, $X_0=X_{[\la]}$, and $r=\#\{i:\la_i>0\}$. Every maximal
weight vector of a primary summand is highest. The only possible maximal label of
level $k+2$ is $\nu$, since $\theta$ is the only weight of $V$ at level two and
Lemma~\ref{lem:top} applies. The line of weight $\nu$ occurs once. For a dominant
weight $x$ of level $k+2$ we have $(x+\rho,\theta)=\K+1$. The upper affine
reflection sends $x+\rho$ to $x+\rho-\theta$. This point lies in the closed
geometric alcove, possibly on a finite wall, since $\theta$ is a fundamental
weight in these types. Only $\nu+\rho$ reflects to $\la+\rho$. Thus $X_0$ has
composition labels $\la,\nu$, and every other primary summand has only closed
labels and is semisimple.

Put $q_\la=d_\la=Q_\la$, $y=d_\nu$ and write $[X_0]=N[L_\la]+[L_\nu]$ in
composition classes. By reflection $Q_\nu=-Q_\la$ and $t_\nu$ is conjugate to
$t_\la$. Additivity shows that every closed Hopf-link test sees only the
coefficient $Nq_\la+y$ in this orbit. The corresponding classical coefficient is
$(r-1)q_\la$. Apply Proposition~\ref{prop:row} with distinguished point $\la$
after folding $\nu$ onto $\la$. The other discrepancies have the form in
\eqref{eq:deficits}, with signs controlled by Lemma~\ref{lem:rows}. The
off-diagonal bound \eqref{eq:l1} still holds. For the signed version $\theta$ is
fundamental and folding only decreases the candidate count. We obtain every
interior off-diagonal multiplicity and
\begin{equation}\label{eq:total}
                 Nq_\la+y=(r-1)q_\la .
\end{equation}
The separate values $N$ and $y$, and the number of split $L_\la$ copies, are still unknown.

\running{The scalar ambiguity}
Take $\la=\theta$. The ordinary adjoint diagonal is $r=1$ and the highest label
$2\theta$ also occurs once in the classical row. Its reference dimension is
$Q_{2\theta}=-Q_\theta$. Thus the folded coefficient is zero. In the actual
product we know so far only that
\[
                        N d_\theta+d_{2\theta}=0 .
\]
The number $N$ counts composition factors. To obtain the fusion coefficient we
must count direct summands. In particular one cannot replace $d_{2\theta}$ by its
reference value.

\subsection{A neighbouring weight and its multiplicity}
Choose an occupied node $j$ of least graph distance from the node $p$ with
$\theta=\omega_p$. Let $i_1=p,\ldots,i_l=j$ be the path, allowing $l=1$. Define
\begin{equation}\label{eq:path}
  \gamma=\sum_{t=1}^l\alpha_{i_t},\qquad
  \beta=\theta-\gamma,\qquad \xi=\la+\beta .
\end{equation}
The path is of type $A_l$, so $\gamma$ is a root. As $(\theta,\gamma)=1$, also
$\beta=s_\gamma\theta$ is a root. Both have level one. At the path endpoints the
Dynkin coordinates of $\gamma$ are one for $l>1$, the inner coordinates vanish and
outside the path they are nonpositive. For $l=1$ the sole path coordinate is two.
Hence the only negative coordinate of $\beta$ is $-1$ at $j$, and $\xi\in\wall$.

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:channel}
The $\xi$-primary summand of $X$ is $L_\xi$.
\end{lemma}
\begin{proof}
There is no second dominant label of this orbit through level $k+2$. Indeed
reflection of a point one step beyond the upper wall lands strictly below it. By
Corollary~\ref{cor:closed} the summand is semisimple, and top projection into the
root line $V[\beta]$ bounds its multiplicity by one.

Let $q=\exp(\pi\mathrm i/\K)$ and let $e_\theta$ be a top vector of $V$. Set
\[
 u_t=F_{i_t}\cdots F_{i_1}e_\theta,\qquad
 v_t=F_{i_{t+1}}\cdots F_{i_l}v_\la\qquad(0\le t\le l)
\]
with the empty products understood. Each weight along the forward path in $V$ is a
root. At step $t$ the preceding root has coordinate one at $i_t$ and cannot be
raised there, so $E_{i_t}u_t=u_{t-1}$ by the simple-root relation. In particular
every $u_t$ is nonzero. Compare the adjoint basis in \cite{LusztigAdj}.

Write $[b]_q=(q^b-q^{-b})/(q-q^{-1})$. Put $b_t=1$ for $t<l$ and $b_l=\la_j$. A
highest vector is
\begin{equation}\label{eq:vector}
       w=\sum_{t=0}^l a_t\,v_t\otimes u_t,\qquad
       a_0=1,\quad a_t=-q[b_t]_q a_{t-1}.
\end{equation}
Indeed in $E_{i_t}w$ the terms $t-1,t$ give the common vector $v_t\otimes u_{t-1}$
with coefficients $q[b_t]_q a_{t-1},a_t$. To see the first coefficient, the
$i_t$-coordinate of $v_t$ is one if $t<l$ and $\la_j$ otherwise, and $K_{i_t}$
acts on $u_{t-1}$ by $q$. Deleting a lowering at any other position disconnects
the chain. The next lowering then commutes past the remaining chain and kills the
highest vector, by the choice of the nearest occupied node on the first factor and
by $\theta=\omega_p$ on the second. All other raisings commute through. Higher
raising divided powers vanish by weight since each path node occurs only once in
$\gamma$. The term with first factor $v_\la$ is nonzero because $1\le\la_j<\K$.
The cyclic module generated by $w$ has highest weight $\xi$ and is contained in
the required primary summand.
\end{proof}

\subsection{Nearest points of the two orbits}
The following distance argument is also used in the proof of
\cite[Lemma~11]{Sawin}. We need it in both directions.
Let $x=\lambda+\rho$, $z=\xi+\rho$ and $s_0$ be reflection in the affine wall
$(u,\theta)=\K$. Then $x$ is interior, $s_0x=\nu+\rho$ and $z$ lies on just that
wall. The three distances between $x,s_0x,z$ are all $\sqrt2$, as the difference
vectors are roots.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,ink, font=\small]
 \coordinate (x) at (0,0);
 \coordinate (y) at (4.2,0);
 \coordinate (z) at (2.1,3.6373);
 \fill[ink!4] (-.85,-.58) rectangle (2.1,4.12);
 \draw[ink!65,densely dashed] (2.1,-.65)--(2.1,4.22);
 \draw[->,thick] (x)--node[above left]{$\beta$}(z);
 \draw[->,thick] (z)--node[above right]{$\gamma$}(y);
 \draw[->,thick] (x)--node[above,pos=.38]{$\theta$}(y);
 \fill (x) circle(1.9pt) (y) circle(1.9pt);
 \draw[fill=white,thick] (z) circle(2.3pt);
 \node[below=3pt] at (x) {$\lambda+\rho$};
 \node[below=3pt] at (y) {$\nu+\rho$};
 \node[right=5pt] at (z) {$\xi+\rho$};
 \node[anchor=west,align=left] at (5.2,3.15) {Translation to the wall};
 \node[anchor=west] at (5.2,2.52) {$F L_\lambda=L_\xi,\quad F L_\nu=0$};
 \draw[ink!35] (5.3,1.94)--(10.7,1.94);
 \node[anchor=west] at (5.2,1.36) {Translation back};
 \node[anchor=west] at (5.2,.73) {$B=(L_\xi\otimes V)_{[\lambda]}$};
 \node[anchor=west] at (5.2,.16) {$[B]=2[L_\lambda]+[L_\nu]$};
\end{tikzpicture}
\caption{The affine wall bisects the edge joining the two shifted weights. The
equalities on the right are consequences of the rank
calculation.}\label{fig:geometry}
\end{figure}

\begin{lemma}\label{lem:distance}
For any affine Weyl element $w$,
\[
 \|x-wz\|\le\sqrt2\ \Longrightarrow\ wz=z,\qquad
 \|z-wx\|\le\sqrt2\ \Longrightarrow\ wx\in\{x,s_0x\}.
\]
The first assertion holds also with $s_0x$ in place of $x$.
\end{lemma}
\begin{proof}
If $wz$ is outside the closed alcove, reflecting it across any violated bounding
wall strictly decreases the distance to the interior point $x$. Discreteness gives
termination and the unique representative is $z$. This rules out distance at most
$\sqrt2$ for any other point. For the second assertion apply the first to
$w^{-1}z$ and use $\operatorname{Stab}(z)=\{1,s_0\}$. The last statement follows
from $s_0z=z$.
\end{proof}
\subsection{The two bounds}\label{sec:rank}
For the remainder of this section abbreviate $S_0=L_\la$, $S_1=L_\nu$, $J=L_\xi$. Define
\[
       F M=(M\otimes V)_{[\xi]},\qquad B=(J\otimes V)_{[\la]} .
\]
The symbol $B$ now denotes a module. Tensor product and primary projection are
exact. Since $V$ is self-dual, for objects $M$ with composition factors among
$S_0,S_1$ rigidity gives both adjunctions
\begin{equation}\label{eq:adj}
 \Hom(M,B)\simeq\Hom(FM,J),\qquad
 \Hom(B,M)\simeq\Hom(J,FM).
\end{equation}
The object $B$ is negligible by partial trace because $J$ is negligible.

Lemma~\ref{lem:channel} gives $FS_0=J$. Every maximal label of $FS_1$ is $\xi$ by
Lemmas~\ref{lem:top} and~\ref{lem:distance}, since the weights of $V$ have norm at
most $\sqrt2$. All other composition labels would be dominated by $\xi$ and in the
same orbit, hence also equal to $\xi$. It follows that $FS_1=J^{\oplus e}$ for
some $e\ge0$. Every $FM$ in \eqref{eq:adj} is a sum of copies of $J$ by exactness
and splitting of self-extensions. In particular
\begin{equation}\label{eq:lower}
                  \dim\Hom(X_0,B)=N+e\ge N .
\end{equation}

By \eqref{eq:adj} there is a unique $S_0$ subobject and a unique $S_0$ quotient of
$B$ up to scalars. Their composite $S_0\to B\to S_0$ vanishes, since otherwise
$S_0$ would be a retract of a negligible object despite $q_\la\ne0$. Thus
$b=[B:S_0]\ge2$. The converse direction of Lemma~\ref{lem:distance} restricts the
maximal labels of $B$ to $\lambda,\nu$. All composition labels therefore have
level at most $k+2$ and belong to this same pair. If there were only $S_0$
factors, $B$ would be a nonzero semisimple sum of dimension $bq_\la\ne0$. The
$\nu$-weight line is unique by top projection into $V[\nu-\xi]=V[\gamma]$. We have
proved
\begin{equation}\label{eq:back}
             [B]=b[S_0]+[S_1],\quad b\ge2,\qquad bq_\la+y=0 .
\end{equation}

Evaluation on the $\nu$ line maps $\Hom(X_0,B)$ to a one-dimensional space. Any
map in its kernel has image with no $S_1$ factor, by exactness of taking a weight
space. The image is semisimple and lies in the unique $S_0$ subobject of $B$.
Write $h=\dim\Hom(X_0,S_0)=\dim\Hom(S_0,X_0)$, where the equality follows by
moving the self-dual $V$ across the Hom space before projection.
Lemma~\ref{lem:rows} now gives
\begin{equation}\label{eq:sandwich}
                 N\le N+e=\dim\Hom(X_0,B)\le h+1\le r+1 .
\end{equation}
Subtracting \eqref{eq:back} from \eqref{eq:total} gives $N-b=r-1$. Since $b\ge2$,
every bound in \eqref{eq:sandwich} is attained. Consequently
\begin{equation}\label{eq:saturated}
       b=2,\qquad N=r+1,\qquad h=r,\qquad e=0,\qquad y=-2q_\la .
\end{equation}
This is the only point in the rank calculation at which the folded row identity is needed.

\subsection{Splitting and the two-simple category}\label{sec:two}
\begin{proof}[Proof of Theorem~\ref{thm:wall}, the splitting and the Loewy layers]
Remove a maximal split sum $S_0^{\oplus a}$ from $X_0$ and call the remainder
$T_\la$. A summand missing the unique $\nu$ line would be semisimple with all
factors $S_0$. Thus $T_\la$ is indecomposable. Put $u=h-a$. The $S_0$ parts of the
socle and head of $T_\la$ both have multiplicity $u$. The composite from the
former to the latter vanishes by maximality of $a$. Therefore $2u\le N-a=u+1$. If
$u=0$, $T_\la$ has length two with factors $S_0,S_1$, forcing an $S_0$ subobject
or quotient. Hence $u=1$ and $a=r-1$.

Let $\D$ be the Serre subcategory on $S_0,S_1$. Since $e=0$, for every $M\in\D$ we
have $FM\simeq J^{\oplus[M:S_0]}$. Both Hom functors in \eqref{eq:adj} are exact
on $\D$ and their dimensions are $[M:S_0]$. Thus $B$ is projective and injective
there, with simple head and socle $S_0$ and middle factor $S_1$.

The socle of $T_\la$ contains one $S_0$. If it contained $S_1$ as well, the
quotient by $S_1$ would be $S_0^{\oplus2}$ by self-extension splitting,
contradicting $\dim\Hom(T_\la,S_0)=1$. Extend the inclusion of the socle into $B$
to a map $T_\la\to B$ by injectivity. Its kernel misses the socle, hence is zero.
Equal lengths give $T_\la\simeq B$. In particular $T_\la$ is negligible. This
proof applies to every permitted choice of $j$ in \eqref{eq:path}.

Finally $\dim\End(B)=[B:S_0]=2$ by \eqref{eq:adj}. The map from $B$ onto its head
followed by the inclusion of the socle is nonzero and has square zero. Together
with the identity it gives $\End(T_\la)\simeq\C[\varepsilon]/(\varepsilon^2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wall}, the quiver assertion]
Let $P_1=\operatorname{rad} B$, a nonsplit extension of $S_1$ by $S_0$. For an
epimorphism $M\to P_1$ in $\D$, lift a top vector of weight $\nu$ and let $W'$ be
its cyclic span. The lift is highest since all weights are bounded by $\nu$. Hence
$[W':S_1]=1$, and the image is all of $P_1$ since it contains the top line of a
nonsplit extension. Evaluation on the generator injects $\Hom(W',B)$ into the line
$B[\nu]$. By \eqref{eq:adj}, $[W':S_0]\le1$. The epimorphism $W'\to P_1$ is
therefore an isomorphism. This proves that $P_1$ is projective.

Now $B\oplus P_1$ is a projective generator. Both off-diagonal Hom spaces have
dimension one and $\End(P_1)=\C$ by cyclicity. The maps $P_1\hookrightarrow B$ and
$B\twoheadrightarrow S_0\hookrightarrow P_1$ compose to zero on $P_1$ and to a
nonzero square-zero map on $B$. Together with the two identities these give all
five basis maps. Morita equivalence proves the assertion.
\end{proof}

This is the rank-one algebra appearing in \cite[Section~5.1.1]{Stroppel}. The
calculation concerns the two-label Serre subcategory. Projectivity in the whole
linkage class is not asserted.

\running{The invisible summand}
The path has a single node $p$ and $\xi=2\theta-\alpha_p$. The two bounds force
$N=b=2$, $h=1$ and $d_{2\theta}=-2Q_\theta$. Thus $X_0=T_\theta$ has layers
$L_\theta,L_{2\theta},L_\theta$ and no split adjoint copies. Its quantum dimension
is $2Q_\theta+d_{2\theta}=0$. To see why the whole object disappears, recall that
$T_\theta$ is a retract of $L_\xi\otimes L_\theta$ with $L_\xi$ negligible. Hence
every endomorphism of $T_\theta$ has zero quantum trace.

For comparison take $D_4$ at level three and let $\la=\omega_1+\omega_3+\omega_4$,
numbering the central node two. Here $r=3$. Of the four $L_\la$ composition
factors in $X_0$, two split off and two occur in the head and socle of $T_\la$. In
both examples the nonsplit part has the same three layers.

\Needspace{9\baselineskip}
\section{Tensor closure and modularity}\label{sec:modular}
\subsection{Generation}
In the quotient by negligible morphisms let $\mathcal A_k$ be the full additive
subcategory on the images $\overline L_x$ for $x\in I_k$. Their pairwise Hom
spaces are zero for distinct labels and scalar for equal labels, since
$d_x=Q_x>0$. Hence $\mathcal A_k$ is semisimple and closed under retracts. It is
stable under duals because $-w_0$ preserves level. The closed rows of
Section~\ref{sec:generators} and Theorem~\ref{thm:wall} show that it is stable
under tensoring by the generators in $\gen$.

\begin{lemma}\label{lem:connected}
The undirected graph on $I_k$ given by the off-diagonal generator entries is connected.
\end{lemma}
\begin{proof}
All steps are reversible using dual generators. In type $A$ remove any occupied
fundamental weight. In other types every nonzero minuscule label is joined to
zero. If $\la$ is nonzero and nonminuscule, there exists a positive short root
$\beta$ with $\langle\la,\beta^\vee\rangle\ge2$, since the highest coroot is the
coroot of the highest short root. Choose such a root of least height. If $\beta$
is simple, $\la-\beta$ is dominant by the inequality. Otherwise any positive
$\langle\beta,\alpha_i^\vee\rangle$ is one, by the length comparison and
integrality. Then $s_i\beta$ is a positive short root of smaller height.
Necessarily $\la_i>0$, since reflection at an unoccupied node would preserve the
inequality. Hence again $\la-\beta$ is dominant. Its level does not increase, and
$H(\la-\beta)<H(\la)$.

The required $\eta$ is available whenever this step occurs. In the unequal-length
case its level is one. In simply laced type every nonzero label of level one is
minuscule. Repeated descent therefore reaches zero.
\end{proof}

Every $\overline L_x$ is now a retract of a word in the generators by following a
path from the vacuum. Tensoring another alcove image with this word and taking the
retract proves tensor closure. The argument includes $k=0$, when there is just the
unit. The category inherits its ribbon structure from the quotient.

\subsection{Modularity before the interior character formula}
The following proof records the order of implications. In particular, we never
need an equality of interior formal characters to obtain an invertible Hopf
matrix.

\begin{prop}\label{prop:mod}
Suppose the alcove support is tensor closed and $d_x=Q_x$ on $I_k$. Then its Hopf
matrix is invertible, $p_{L_y}=\chi_y$ on $I_k$ as formal characters, and the
unnormalized Hopf matrix equals $S$.
\end{prop}
\begin{proof}
Order the interior labels by increasing height. Triangularity and Weyl invariance
give $p_{L_y}=\sum_x U_{xy}\chi_x$ with $U$ upper unitriangular, because every
dominant weight below $y$ is interior. The actual Hopf matrix $A$ satisfies
\begin{equation}\label{eq:compare}
             A_{xy}=Q_x p_{L_y}(t_x),\qquad A=SU .
\end{equation}
By Lemma~\ref{lem:alternant} it is invertible. This proves modularity.

We give the short orthogonality argument to avoid any assumption of categorical
unitarity. For a fixed $x$ the ratios $A_{xy}/Q_x$ define a character of the
fusion ring in $y$. Indeed open loops multiply under tensor product and negligible
summands have zero closed trace. Thus the rows of $A$ are simultaneous left
eigenvectors of the multiplication matrices. Rigidity makes the multiplication
matrix of the dual the adjoint matrix, and braiding makes the matrices commute.
The family is normal. The eigencharacters are distinct by invertibility, hence the
rows are mutually orthogonal.

It follows that $AA^*$ is diagonal. Symmetry of the Hopf matrix gives
$A^*A=\overline{AA^*}=AA^*$. This diagonal matrix commutes with $A$ and so is
scalar because the vacuum column is nowhere zero. The scalar is $\sum_xQ_x^2$. By
Lemma~\ref{lem:alternant} and \eqref{eq:compare}, $U$ is unitary. An upper
unitriangular unitary matrix is the identity. This proves both assertions.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:induction} supplies the dimensions. The generator rows, including
the splitting in Theorem~\ref{thm:wall}, give tensor closure by
Lemma~\ref{lem:connected}. The character input at the specialized parameter is
bounded by $2m$ for \eqref{eq:actualcolour}, or by $m(s-1)$ for \eqref{eq:signed}.
Proposition~\ref{prop:mod} and \eqref{eq:input} identify the Hopf and twist
matrices. In particular, with $\mathcal S=S/(\sum_xQ_x^2)^{1/2}$, simultaneous
diagonalization gives the actual tensor multiplicities in $\mathcal A_k$ as
\[
 \dim\Hom_{\mathcal A_k}(\overline L_z,\overline L_x\otimes\overline L_y)
   =\sum_{u\in I_k}
      \frac{\mathcal S_{xu}\mathcal S_{yu}\overline{\mathcal S_{zu}}}
           {\mathcal S_{0u}} .
\]
This is the Verlinde formula in our choice of Cartan phases.
\end{proof}

\begin{cor}\label{cor:proper}
Whenever a crossing as in Theorem~\ref{thm:wall} occurs, $\mathcal A_k$ is a
proper subcategory of the ambient trace quotient.
\end{cor}
\begin{proof}
Equation~\eqref{eq:saturated} gives $d_\nu=-2Q_\la\ne0$. Thus the simple $L_\nu$
survives in the ambient quotient and has no morphism to or from any interior
simple. On the other hand its occurrence inside $T_\la$ contributes no separate
summand to the product in $\mathcal A_k$.
\end{proof}

\running{The fusion coefficient}
By Theorem~\ref{thm:wall} the primary summand at $\theta$ has $r-1=0$ split copies
of $L_\theta$. All other primary summands have different central characters. Hence
\[
     N_{\theta,\theta}^{(2)\,\theta}
       =\dim\Hom_{\mathcal A_2}(\overline L_\theta,
                 \overline L_\theta\otimes\overline L_\theta)=0 .
\]
In particular $L_{2\theta}$ survives individually in the ambient quotient even
though the product in $\mathcal A_2$ contains no trace of its extension by the
adjoint factors.

\subsection{An alternative reconstruction criterion}\label{sec:max}
If wall vanishing is given independently, the dimension argument for closed
generator rows extends to the entire graph. It even supplies nonvanishing of all
interior dimensions. We isolate the precise change of inputs.

\begin{theorem}[Alternative reconstruction criterion]\label{thm:max}
Use the structural inputs \textup{(i)} and \textup{(ii)} of
Section~\ref{sec:inputs}. In place of calibration assume separation of shifted
affine orbits, the ordinary characters of the generators in $\gen$, and vanishing
of the dimensions of the first-wall simples in generator products. Assume the
nonzero wall channel of Lemma~\ref{lem:channel} in the crossing rows. Then
$d_x=Q_x$ throughout $I_k$, and the closure, crossing and modularity conclusions
of Theorems~\ref{thm:main} and~\ref{thm:wall} hold. The proof requires no further
Hopf-link tests on the rows.
\end{theorem}
\begin{proof}
Form a nonnegative matrix $A$ by summing the classical generator rows restricted
to $I_k$, with one subtracted from the adjoint diagonal exactly in the crossing
rows. The correction is allowed since $r\ge1$ there. Put $D=\sum_{g\in\gen}Q_g$.
Classical character products at $t_0$, zero wall values and $Q_\nu=-Q_\la$ give
$AQ=DQ$. Its off-diagonal graph is connected by the root argument of
Lemma~\ref{lem:connected}, which only uses the prescribed steps.

For a row $\la$ with $d_\la\ne0$ let $M_{\la x}$ count actual split copies in the
closed products and off the crossing diagonal. In the crossing use $N-b$ as the
effective diagonal contribution. Indeed \eqref{eq:back} and \eqref{eq:sandwich}
used only $d_\la\ne0$ and the given wall input. With $q_\la$ there replaced by
$d_\la$, they imply
\[
                  y=-bd_\la,\qquad b\ge2,\qquad N\le r+1.
\]
By Lemma~\ref{lem:rows} and dimension multiplicativity, on every such row we have
\[
 M_{\la\la}\le A_{\la\la},\qquad
 0\le M_{\la x}\le A_{\la x}\quad(x\ne\la),\qquad
 \sum_x M_{\la x}d_x=Dd_\la .
\]
The effective diagonal may initially be negative.

Choose $\la$ attaining $R_0=\max_x |d_x|/Q_x$. This number is positive by the
vacuum. Since $D-A_{\la\la}\ge0$ by the reference equation,
\begin{align*}
 (D-A_{\la\la})|d_\la|
 &\le (D-M_{\la\la})|d_\la|
    =\left|\sum_{x\ne\la}M_{\la x}d_x\right|\\
 &\le R_0\sum_{x\ne\la}A_{\la x}Q_x
    =(D-A_{\la\la})|d_\la|.
\end{align*}
Equality gives $M_{\la x}=A_{\la x}$ at every entry in this row and every
neighbour attains the maximum. Equality in the triangle inequality fixes the phase
of each neighbour to that of $d_\la$ whenever there is a neighbour. Propagating
along the graph and using $d_0=Q_0=1$ proves $d=Q$ and equality of all rows. In
the singleton case the vacuum equation suffices. Since each individual generator
contribution had its own upper bound, equality holds for each generator
separately. In particular $N-b=r-1$, giving \eqref{eq:saturated}. The splitting
and modularity proofs now apply unchanged.
\end{proof}

\Needspace{9\baselineskip}
\section{Infinitesimal reconstruction}\label{sec:deriv}
A closed link with $T_\la$ on one strand has value zero for every probe. By
Theorem~\ref{thm:wall}, however, $\End(T_\la)$ is two-dimensional. Its radical is
a line of square-zero operators. We will normalize this line by the twist, then
compute the coefficient of the open loop on it. This is the first step in the
paper that requires a deformation.

\subsection{The extra hypothesis}
Keep the simply laced crossing of Theorem~\ref{thm:wall}. For a Laurent polynomial
$p=\sum_\mu n_\mu\e^\mu$, where $\e^\mu(t)=t(\mu)$, define
\[
             \partial_\theta p(t)=\sum_\mu n_\mu(\mu,\theta)t(\mu).
\]
Equivalently, this is the derivative at $v=0$ of $p(t\exp(v\theta))$. The highest
root is long, so this coroot direction is normal to the affine wall.

Use a local parameter $u$ with $q=\exp u$ and $u_0=\pi\mathrm i/\K$. Work over
$\C[[u-u_0]]$ with fraction field $\C((u-u_0))$. Lift $J=L_\xi$ and $V$ on the
free highest-weight lattices of labels $\xi,\theta$. Their specializations are
simple by Corollary~\ref{cor:closed}. Use free weight-graded lifts of the probes
with regular ribbon maps and generic eigenvalues as in \eqref{eq:input}. For our
colours take sums, duals and tensor products of fundamental lattices. Dualization
sends $\e^\mu$ to $\e^{-\mu}$. The divided-power form of the quasi-$R$-matrix and
the weight Cartan phases provide the regular operators in this setting
\cite[Section~1]{Sawin}. Equivalently one may use integral tensor words and the
projectors in Appendix~\ref{app:alternative}.

\subsection{The collision of two eigenvalues}
\begin{proof}[Proof of Theorem~\ref{thm:derivative}]
We work on $B=(J\otimes V)_{[\la]}\simeq T_\la$ from Section~\ref{sec:rank}. On
the generic product of labels $\xi,\theta$ both $\la=\xi-\beta$ and
$\nu=\xi+\gamma$ occur once by the classical adjoint rule. These are the only
labels in this row that specialize to the orbit of $\la$. Indeed the converse
distance estimate in Lemma~\ref{lem:distance} applies to every classical
candidate.

Isolate this pair without separating its members. For $Z_{C_\Phi}$ write the
generic eigenvalues as $p_{C_\Phi}(t_b(u))$, where
$t_b(u)(\mu)=\exp(2u(\mu,b+\rho))$. Form two monic polynomials with these roots,
one for the pair and one for the remaining labels of the classical row. Their
resultant is a unit because the reduced polynomials have disjoint root sets. The
Chinese remainder projector, equal to one on the pair and zero on the rest, is
regular. The product of the polynomials annihilates the generic operator and hence
the integral one by freeness. Here the dual in \eqref{eq:actualcolour} acts by
inversion of the weights before evaluation. The projected free summand specializes
to $B$ and has generic character $\chi_\la+\chi_\nu$.

On this summand put $A(u)=\vartheta_\la(u)^{-1}\vartheta(u)$. Its two generic
eigenvalues are $1$ and
\[
 a(u)=\exp\big(u(\|\nu+\rho\|^2-\|\la+\rho\|^2)\big)
      =\exp(2\K u).
\]
Put $\mathcal N_B=\vartheta_\la^{-1}\vartheta_B-\id$. The identity $(A-1)(A-a)=0$
specializes to $\mathcal N_B^2=0$. The denominator of the generic projector
$(A-1)/(a-1)$ has a simple zero. If $\mathcal N_B$ vanished, the projector would
be regular, since every entry of the numerator would be divisible by $u-u_0$. Both
it and its complement have positive generic rank. Their images would specialize
with the same ranks and split the indecomposable $B$, a contradiction. Thus
$\mathcal N_B$ is a nonzero radical endomorphism, with image the socle by
Section~\ref{sec:two}. Naturality transfers it to $\mathcal N$ on $T_\la$ and
gives zero for the normalized twist minus the identity on the split simple
summands of $X_0$.

\smallskip\noindent\emph{The scalar multiplying the radical generator.}
Put $z_b(u)=p_U(t_b(u))$. On the generic summand the two eigenspaces give the identity
\[
 Z_U=z_\la(u)\id+
     \frac{z_\nu(u)-z_\la(u)}{a(u)-1}(A(u)-\id).
\]
The quotient is regular since $z_\nu(u_0)=z_\la(u_0)$. Put $x=\la+\rho$. The
equality $\nu+\rho=s_\theta x+\K\theta$ and Weyl invariance of $p_U$ rewrite the
difference in the numerator as
\[
 \sum_\mu n_\mu\exp(2u(\mu,x))
      \big(\exp(-2u\K(\mu,\theta))-1\big).
\]
Each parenthesis vanishes at $u_0$. Differentiating there and dividing by
$a'(u_0)=2\K$ proves \eqref{eq:derivative}, including its sign.

\smallskip\noindent\emph{Nonvanishing for one colour at every level.}
Finally, $t_\la$ is regular. Some fundamental character has nonzero derivative in
direction $\theta$ there. Indeed, prescribe an arbitrary first jet at $t_\la$ and
zero first jets at the other points of its Weyl orbit. This is possible by the
Chinese remainder theorem for the squares of the distinct maximal ideals in the
Laurent ring. Summing the translates gives an invariant with the prescribed jet,
since the stabilizer is trivial. The fundamental characters generate that
invariant ring over $\C$.

Each $\partial_\theta\chi_{\omega_i}(t_\la)$ is an algebraic integer of house at
most $\lev(\omega_i)D_i$, because $|(\mu,\theta)|\le\lev(\omega_i)$ on its
weights. The same divisibility argument as in Section~\ref{sec:packing} now gives
$\partial_\theta f(t_\la)\ne0$. Its house is at most $mD_Y<R$, since the
highest-root string gives $m<D_*$. For either colour the derivative modulo $R$ is
exactly $\partial_\theta f(t_\la)$, all later terms being integral multiples of
$R$. Thus both $C_\Phi$ and $C'_\Phi$ have nonzero derivative. In either case
\eqref{eq:derivative} recovers $\mathcal N$ from the open loop and the identity,
proving the generation assertion.
\end{proof}

\subsection{The local trace pairing}
A partial trace through the neighbouring wall detects the radical before any
deformation is chosen. Deformation also gives its value on the normalized twist.
\begin{cor}[A trace on the wall summand]\label{cor:partial}
Write $i:B\to J\otimes V$ and $\pi:J\otimes V\to B$ for the primary inclusion and
projection. Define a functional on $\End(B)$ by the partial trace
\[
             \tau_B(b)\id_J=\operatorname{ptr}_V(i b\pi).
\]
For every $M\in\D$ the pairing $\Hom(M,B)\times\Hom(B,M)\to\C$ given by
$(f,g)\mapsto\tau_B(fg)$ is perfect. This statement holds at the fixed parameter.
In the deformation above let $Q_\xi(u)=\chi_\xi(t_0(u))$. Then
\[
           \tau_B(\mathcal N_B)=-\frac{2\K Q_\la}{Q'_\xi(u_0)}.
\]
Here $\mathcal N_B=\vartheta_\la^{-1}\vartheta_B-\id$.
\end{cor}
\begin{proof}
Bend the $V$-strand in the partial trace. Under the two adjunctions \eqref{eq:adj}
with mutually dual cups and caps the pairing is composition from $J$ through $FM$
back to $J$. It is perfect since $FM$ is a direct sum of copies of $J$. For the
formula, take the regular lift $A(u)-1$ on the projected summand. Its generic full
trace is $(a(u)-1)\chi_\nu(t_0(u))$. On the other hand the partial trace on the
cyclic module lifting $J$ is scalar, so the full trace equals that scalar times
$Q_\xi(u)$. The latter has a simple zero since exactly the highest-root factor
vanishes in the Weyl product. Differentiate at $u_0$ and use $Q_\nu=-Q_\la$.
\end{proof}

\running{What the open strand retains}
For the negligible summand in $L_\theta^{\otimes2}$ one obtains
\[
 \End(T_\theta)=\C\id\oplus\C\mathcal N,\qquad
 Z_{C_\Phi}|_{T_\theta}-p_{C_\Phi}(t_\theta)\id
       =-(\partial_\theta p_{C_\Phi})(t_\theta)\mathcal N\ne0 .
\]
The image of this difference is the adjoint socle. Closing the strand erases it.
The partial trace of Corollary~\ref{cor:partial} detects it because $Q_\theta>0$
and the wall zero is simple. Thus the same colour that computes the folded
coefficient in Section~\ref{sec:neighbour} also detects the extension.

For ribbon Jordan factors and derivatives in the restricted $\mathfrak{sl}_2$
setting see \cite[Theorem~1.3 and Section~5.3]{FGST} and
\cite[Section~3.7]{Murakami}. The pairing here concerns the single translated
object $B$ and the two-simple Serre subcategory. Extending it to a modified trace
on a tensor ideal would require further compatibility, as in
\cite[Section~3.2]{HW}.

\Needspace{9\baselineskip}
\section{Quantitative refinements and outlook}\label{sec:examples}
\subsection{Calibration height and the size of the probe}
With $a_i^\vee=\lev(\omega_i)$, the number of different cyclic labels allowed by
the first construction is bounded by
\begin{equation}\label{eq:cost}
 B_\Phi=\# I_{2m}=[z^{2m}]\,\frac1{1-z}\prod_i\frac1{1-z^{a_i^\vee}} .
\end{equation}
This follows by counting the nonnegative Dynkin labels with a slack variable. The
table gives the size of the entire allowed list. A particular colour need not use
every entry.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcl@{}}
\toprule
Root system & $2m$ & $B_\Phi$\\
\midrule
$A_n,C_n$ & 2 & $\binom{n+2}{2}$\\
$B_2$ & 2 & 6\\
$B_n,\ n\ge3$ & 4 & $15+6(n-2)+\binom{n-1}{2}$\\
$D_n,\ n\ge4$ & 4 & $35+10(n-3)+\binom{n-2}{2}$\\
$E_6,E_7,E_8$ & $6,8,12$ & $139,208,270$ respectively\\
$F_4,G_2$ & $6,4$ & $39,9$ respectively\\
\bottomrule
\end{tabular}
\end{center}
The number of predecessor and generator rows is at most $|\ac|-1+|\gen||\I|$. If
multiplicities of summands are charged, the dimension of the colour
\eqref{eq:actualcolour} is $R^2+D_Y+RD_Y^2$. Exact encoding trades large
multiplicities for a single scalar. For $k<2m$ the calibration already covers
$\ac$. In particular, at $E_{8,2}$ the height bound gives no saving on the closed
labels. Its force is that the same list of $270$ labels works as the level grows.

A smaller alternative uses the unit, all fundamental colours, and
$\bigoplus_i\Delta_{\omega_i}\otimes\Delta_{\omega_i}^\vee$. The corresponding
nonnegative test function at $a$ is
$\sum_i|\chi_{\omega_i}(t_x)-\chi_{\omega_i}(t_a)|^2$. This gives $n+2$
uncompressed tests in rank $n$ with the same height bound.

\subsection{Height one in types \texorpdfstring{$A$ and $C$}{A and C}}
\begin{prop}\label{prop:heightone}
In types $A_{n-1}$ and $C_n$ the positive version of Theorem~\ref{thm:main} needs
only the unit and the fundamental cyclic modules. They too can be combined into a
single colour.
\end{prop}
\smallskip\noindent\emph{Proof outline.}
In type $A$ the fundamental characters are the elementary symmetric functions of
the defining eigenvalues. Evaluating their characteristic polynomial at a top
eigenvalue gives a linear test of fixed sign on all candidates. In type $C$ one
uses the paired eigenvalues and forces the top coordinates successively.
Appendix~\ref{app:height} gives the endpoint arguments, including labels on the
first wall.

\subsection{Why reducible colours matter}
\begin{prop}\label{prop:obstruction}
In type $D_{2n}$, $n\ge2$, no single irreducible colour separates the interior
labels at any positive level.
\end{prop}
\begin{proof}
The centre $P^\vee/Q^\vee$ of the simply connected group is $\Z/2\times\Z/2$. A
character supported on one root-lattice coset transforms under the centre by a
single linear character, with a nontrivial kernel. Choose a nonidentity element
$z$ in that kernel. Its translate of $t_0$ represents a different interior orbit.

For completeness, take the representative $u\mapsto wu+\gamma$ of $z$ preserving
the unit affine alcove. It exists by composing translation by a coweight with the
unique affine Weyl element returning that alcove to itself. Here $\gamma\ne0$
since a finite Weyl element preserving the dominant chamber is the identity. In
simply laced type the point $\rho/h^\vee$ is equidistant from all the bounding
walls, hence fixed. At scale $\K$ we get $w\rho+\K\gamma=\rho+k\gamma$. Thus
$zt_0$ is conjugate to $t_{k\gamma}$, and $k\gamma$ and zero are distinct interior
labels for $k>0$. Every irreducible colour has weights in one coset and fails to
distinguish such a pair.
\end{proof}

\subsection{Beyond the first crossing}\label{sec:outlook}
Two questions concern the cost of Theorem~\ref{thm:main}. Can one lower the
calibration height from $2m$ to $m$ for the exceptional types?
Proposition~\ref{prop:heightone} suggests looking for supporting linear functions
on the finite sets of candidate character values. How small can the dimension of a
single separating colour be if it must work at every level?
Proposition~\ref{prop:obstruction} rules out some choices without estimating the
minimum.

Theorems~\ref{thm:wall} and~\ref{thm:derivative} rely on two different
one-dimensional spaces. Restriction to the highest-weight line has rank at most
one in \eqref{eq:sandwich}. The radical of $\End(T_\la)$ is also a line, so one
derivative determines the entire nonscalar action. With three or more coincident
labels, interpolation alone would not show that character derivatives generate the
local central algebra. One would first have to determine the extensions, then
compare the span of the higher derivatives with the radical filtration. This is a
concrete obstruction to extending the present argument to higher walls.

\appendix
\Needspace{9\baselineskip}
\section{Auxiliary proofs and verification}\label{app:technical}
\subsection{The integral string argument}\label{app:strings}
\begin{proof}[Proof of Proposition~\ref{prop:hom}]
For a weight module $V$ write
\[
 U_c(V)=\sum_j\sum_{n>c_j} F_j^{(n)}V .
\]
Under the weight-preserving contravariant duality a simple is self-dual, since the
dual has the same highest weight. The induced nondegenerate form pairs each weight
space with itself and transposes the raising divided powers to lowering divided
powers, up to invertible factors. Hence the dimension of the target in
\eqref{eq:top} for $V=L_g$ is the dimension of $(L_g/U_c(L_g))[x-c]$. The
canonical surjection $\Delta_g\to L_g$ induces a surjection on these graded
quotients.

Take the lower global basis $G(b)$ of the generic integrable highest-weight module
with its divided-power lattice $V_{\mathcal A}$ over the Laurent polynomial ring
in the quantum parameter. Its integral string property is
\begin{equation}\label{eq:strings}
 \sum_{n\ge p}F_j^{(n)}V_{\mathcal A}
    =\bigoplus_{\varepsilon_j(b)\ge p}\mathcal A\,G(b)
             \qquad (p\ge1).
\end{equation}
Here $\varepsilon_j$ counts upward steps in the $j$-string. See \cite[p.~230,
property (ii) following Definition~2.4]{Kashiwara}. The same basis works for all
$j$. Taking the union of the indicated subsets for $p=c_j+1$ therefore describes
$U_c$ as a direct summand weight by weight. The image after specialization is the
span of exactly that subset. The quotient has the classical dimension at every
parameter. Keeping all $n\ge p$ in \eqref{eq:strings} is important when a quantum
factorial vanishes.

At parameter one the desired classical dimension is the multiplicity $N_{cg}^x$.
Indeed take coinvariants for the negative nilpotent Lie algebra in
$V_c^{\cl}\otimes V_g^{\cl}$. Each classical simple contributes its top line.
Moving lowering words from the first factor onto the second by the antipode
identifies the coinvariants with $V_g^{\cl}/\sum_j F_j^{c_j+1}V_g^{\cl}$ shifted
by $c$. To see that these are all relations, use the highest-vector presentation
of $V_c^{\cl}$ as a module for the negative enveloping algebra. The defining left
ideal is generated by $F_j^{c_j+1}$, and the antipode reverses the order of every
word. This gives exactly the displayed sum. The weight $x$ calculation proves
\eqref{eq:hom}.
\end{proof}

\subsection{Endpoint tests in types \texorpdfstring{$A$ and $C$}{A and C}}\label{app:height}
\begin{proof}[Proof of Proposition~\ref{prop:heightone}]
Use the feature functions $\chi_{\omega_i}$ in Theorem~\ref{thm:arithmetic}, with
$D=\max D_i$, $B=|W|D_*$ and $R=1+3BD$. Thus
$R^l\one\oplus\bigoplus_{i=1}^l\Delta_{\omega_i}^{\oplus R^{i-1}}$ suffices, where
$l$ is the rank and $R^l\one$ means $R^l$ copies of the unit. It separates the
orbits by successive reduction modulo $R$. We need only show that the available
linear tests force the discrepancies in \eqref{eq:deficits} to vanish. All
generator rows in these two series are closed and follow from dimensions.

\smallskip\noindent\emph{Type $A_{n-1}$.}
Use zero-sum coordinates. Write $\beta=c+\rho$ and let the added fundamental
weight be $\omega_r$. For a candidate $x$ the coordinates $b_i$ of $x+\rho$ are
\[
 b_i=\beta_i+\epsilon_i-r/n,\qquad
 \epsilon_i\in\{0,1\},\qquad \sum_i\epsilon_i=r .
\]
The intervals $[\beta_i-r/n,\beta_i+1-r/n]$ have pairwise disjoint interiors, and
together lie in an interval of length at most $\K$ because $c\in I_k$. For a
coordinate $u$ of $a+\rho$ evaluate
\[
 P_x(u)=\prod_{i=1}^n
      \big(\exp(2\pi\mathrm i u/\K)-\exp(2\pi\mathrm i b_i/\K)\big).
\]
As a function of $x$ this is a linear combination of the unit and fundamental
characters by the exterior powers of the defining module. Removing the common
factor $(2\mathrm i)^n\exp(\pi\mathrm i nu/\K)$ gives
$\prod_i\sin(\pi(u-b_i)/\K)$. Its sign, allowing zero, is fixed because no
interval straddles $u$. The test vanishes at $a$. After orienting the sign,
positivity forces every interior $x$ with nonzero discrepancy to have each
distinct phase of $a+\rho$ among its own phases. If $a$ is interior this implies
equality of the multisets. For a wall label only the two extreme phases can
coincide. The determinant-one condition then forces the remaining phase to be that
duplicate. An interior point cannot have this repetition. Orbit separation and the
constant equation finish the argument.

\smallskip\noindent\emph{Type $C_n$.}
In coordinates with $(e_i,e_i)=1/2$, write $\beta=c+\rho$ and
$x+\rho=\beta+\epsilon$. For the factor $\omega_r$ each $\epsilon_i$ belongs to
$\{-1,0,1\}$ and at most $r$ are nonzero, by the exterior-power realization. The
top adds one in the first $r$ places. Set
\[
 z_i(x)=2\cos(\pi(\beta_i+\epsilon_i)/\K),\qquad
 P_x(t)=\prod_i(t-z_i(x)).
\]
Every coefficient is in the span of the unit and fundamental characters. Indeed
$\prod_i(1+z_i u+u^2)$ gives the exterior characters, which through degree $n$ are
sums of fundamental characters and possibly the unit. Its coefficient of $u^j$ is
the $j$th elementary symmetric function of the $z_i$ plus terms of smaller degree
in this same list.

Evaluate successively at $t_i=2\cos(\pi(\beta_i+1)/\K)$ for $1\le i\le r$. Suppose
that all candidates still carrying a discrepancy satisfy $\epsilon_j=1$ for $j<i$.
The corresponding factors at $t_i$ are fixed and nonzero. For $j>i$ one has
$\beta_j+\epsilon_j<\beta_i+1$. All coordinates lie in $(0,\K]$, so the remaining
product has a fixed sign and vanishes exactly when $\epsilon_i=1$. The top always
gives zero. Positivity forces this equality for every remaining nonzero
discrepancy. After $r$ steps only the top is possible and the constant equation
concludes.
\end{proof}

\subsection{An alternative using integral tensor words}\label{app:alternative}
There is another short proof of the wall input when a parameter family of integral
braidings on tensor words is given. For $a\in\ac$ take a word in fundamental
modules with top $a$. Every dominant weight in the word lies in $\ac$. Over the
local parameter ring use the separating colour $Y$ and write $z_b$ for its generic
loop eigenvalue at $b$. On the word form
\[
             P_a=\prod_{b<a}\frac{Z_Y-z_b}{z_a-z_b}
\]
over the other dominant weights of the word. All denominators are units by
separation at the special parameter. Generically this is the projection onto the
single top summand. The idempotent identity holds integrally by torsion-freeness.
Its weightwise image is a direct summand of a free module over a local ring and
retains its ranks after specialization. Corollary~\ref{cor:closed} then identifies
the image with $L_a$. This argument gives all closed characters if one admits
deformation of arbitrarily long words. The transfer argument of
Section~\ref{sec:input} takes place at one parameter and uses only the fixed list
of cyclic characters.

\subsection{Verification and reproducibility}\label{app:checks}
The proofs in the text are independent of computer calculations. The supplementary
Lean files verify the numerical implications under the indicated hypotheses. They
use Mathlib. The family-specific constructions in CatLib are independent of this
proof.

\begin{center}
\small\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Files & Scope of the Lean checks\\
\midrule
\texttt{Arithmetic}, \texttt{SingleProbe} & Separation by bounded integral traces
and the moment extraction in Theorem~\ref{thm:arithmetic} for $z_x=\delta
w_x$.\\[2pt]
\texttt{LocalMoments}, \texttt{ThreeTests} & Vandermonde and positive moment
identities, including the aggregate at a collision.\\[2pt]
\texttt{Uniform}, \texttt{WallRank} & Numerical induction and consequences of the
Hom bounds in \eqref{eq:sandwich}, given the row hypotheses.\\[2pt]
\texttt{MaxPrinciple} & Matrix comparison for the alternative criterion in
Theorem~\ref{thm:max}, including complex dimensions.\\
\bottomrule
\end{tabularx}
\end{center}

The construction of the quantum-group inputs, the categorical Hom estimates, the
module structure at the crossing and the local deformation are proved on paper.
The decoding procedure of Section~\ref{sec:arithmetic} and
Theorem~\ref{thm:derivative} are outside the scope of the formal checks.

The script \texttt{decoder\_check.py} verifies the four-point counterexample and
tests $4\,212$ instances of Example~\ref{ex:gaussian}, allowing any of the four
nodes to carry the unrestricted coefficient.

For a check on conventions, \texttt{uniform\_check.py} enumerates $104\,487$
generator rows, including $4\,753$ crossings, through level eight in twenty sample
root systems. After clearing the Weyl denominator it checks the reference
dimension products, a quasi-minuscule link identity, affine signs and graph
connectivity. The calculation uses integral Laurent arithmetic modulo $u^{d\K}+1$
with $u=\exp(\pi\mathrm i/(d\K))$. Additionally, \texttt{article\_check.py} tests
the endpoint signs on $22\,023$ type $A$ and $21\,978$ type $C$ rows through level
eight. It verifies the derivative difference used in \eqref{eq:derivative} for the
adjoint character in all $4\,753$ sampled crossings by collecting exponents modulo
$\K$. These tests do not compute ranks in specialized modules.

\section*{Acknowledgements}
The author used a generative AI tool (AI) to help develop and check the
proofs, prepare the supplementary computations, and revise the exposition.

\end{document}